\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,color}
\definecolor{ink}{rgb}{.06,.23,.31}
\usepackage[colorlinks=true,allcolors=ink,pdftitle={How large must an integral realization of a graph be?},pdfauthor={Lukas Koebis}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Dc}{D_{\circ}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}How large must an integral realization\\[3pt] of a graph be?\par}
\medskip
{\normalsize Submitted by Lukas Koebis\par}
\smallskip
{\small 17 December 2026}
\end{center}
\begin{abstract}
Every finite simple graph admits a drawing in the plane with no three vertices collinear in which two vertices are adjacent exactly when their distance is an integer. Motivated by a question of Solymosi, we show that the worst possible minimum diameter for $n$ vertices is between $((1/(2e)+o(1))n\log n)^n$ and $((1/e+o(1))n\log n)^n$. If all vertex coordinates must be rational, the $n$th root of the worst diameter is asymptotic to $n\log n/e$. For graphs whose complements contain no four-cycle, we obtain bounds in terms of the vertex cover number of the complement. In this setting, Heron's formula and Ptolemy's theorem show that each prime dividing a chord denominator on a circle accounts for at most two stars of missing edges. When both stars are needed, a square of the prime divides a common anchor distance. To pass to the plane we use the December 2026 near-line-or-circle theorem for rational distance sets. The circular result is independent of this input.
\end{abstract}

\section{The diameter problem}
An integral realization of a finite simple graph $G$ is an injection of its vertices into the Euclidean plane with no three images collinear, such that $uv$ is an edge if and only if $|u-v|$ is an integer. We identify points with their labels. Let $D(G)$ be the infimum of the diameters of such realizations, and let $\Dc(G)$ be the infimum when all points must lie on one circle. Write $D_n$ and $D_{\circ,n}$ for their respective maxima over the graphs of order $n$. The use of an infimum allows for strict geometric constraints. Our upper bounds give actual realizations and our lower bounds apply to every realization.

Maehara, Ota and Tokushige \cite{mot} proved that every finite graph has an integral realization. Solymosi \cite[Section 4, Problem (2)]{sol} asked about the minimum diameter of a realization of a given graph. We determine the first two terms of its logarithm in the worst case. We also give estimates for a family of individual graphs. Section~\ref{sec:labels} relates individual circular diameters to the minimum cost of an integer labelling when the graph has two universal vertices and coordinates are rational. For $C_4$-free complements, Theorem~\ref{thm:individual} also gives a graph-specific estimate without universal vertices. Logarithms are natural unless indicated.

\begin{theorem}\label{thm:main}
As $n\to\infty$,
\[
 \left(\frac1{2e}+o(1)\right)n\log n
 \le D_n^{1/n}\le D_{\circ,n}^{1/n}
 \le\left(\frac1e+o(1)\right)n\log n.
\]
\end{theorem}

For a graph $H$ let $\tau(H)$ denote the minimum cardinality of a vertex cover, a set meeting every edge. A graph is $C_4$-free if it has no cycle of length four, including cycles with chords.

\begin{theorem}\label{thm:cover}
Put $H=\overline G$ and $t=\tau(H)$. If $H$ is $C_4$-free, then uniformly as $t\to\infty$,
\begin{align*}
 \log D(G)&\ge t(\log t+\log\log t-1-\log 2+o(1)),\\
 \log \Dc(G)&\le t(\log t+\log\log t-1+\log 2+o(1))+O(\log n\log\log n).
\end{align*}
The upper bound holds for every complement. When $H$ is triangle-free and $t=n-o(n)$, the term $+\log 2$ in the upper bound can be omitted.
\end{theorem}

Since $D(G)\le \Dc(G)$, the two leading terms agree to within $O(t)$ when $t\ge (\log n)^2$. The lower bound for $D(G)$ uses a recent arithmetic input only in Lemma~\ref{lem:circle}. The proof for $\Dc(G)$ can omit that input entirely.

\section{Encoding stars by Gaussian primes}
Let $q_j$ be the $j$th prime congruent to $1$ modulo $4$. We will prove
\begin{equation}\label{eq:upper}
 \Dc(G)\le \prod_{j=1}^k q_j,\qquad k=\min\{n,t+\lceil\log_2 n\rceil\}.
\end{equation}
We build on the Gaussian prime construction of \cite{mot}. We use coordinates that can encode many missing edges at a time. First assign distinct words $b_v$ of length $k$ over $\{0,1,2\}$ to the vertices so that $uv$ is an edge of $G$ exactly when the words differ by at most one in every coordinate. To obtain length $n$, use one coordinate for each vertex $x$. Give $x$ value $2$, its neighbours in $H$ value $0$, and all other vertices value $1$. The value $2$ identifies the vertex, and the pairs differing by two in that coordinate are precisely the edges of $H$ incident to $x$. For the other length, use just the coordinates of a minimum cover of $H$ and append distinct binary labels of length $\lceil\log_2 n\rceil$.

Choose $\pi_j\in\Z[i]$ with $q_j=\pi_j\overline{\pi_j}$. These $2k$ Gaussian primes are mutually nonassociate. Put
\[
 M=\prod_{j=1}^k q_j,\qquad
 w_v=\prod_{j=1}^k(\pi_j/\overline{\pi_j})^{b_{vj}},\qquad
 P_v=(M/2)w_v^2.
\]
The points lie on a circle of diameter $M$. For $u\ne v$ put $a_j=b_{uj}-b_{vj}$. Then
\[
 w_u/w_v=A/B,\quad
 A=\prod_{a_j>0}\pi_j^{2a_j}\prod_{a_j<0}\overline{\pi_j}^{-2a_j},\qquad
 B=\prod_j q_j^{|a_j|}.
\]
If $q_j\mid B$, exactly one of $\pi_j,\overline{\pi_j}$ divides $A$. If $q_j$ divided $\operatorname{Im}A$, that Gaussian prime would divide both $A$ and $\overline A$ since $A-\overline A=2i\operatorname{Im}A$. Thus $\operatorname{Im} A$ is coprime to $B$, and $B>1$ makes it nonzero. Both lifts have modulus one, so
\[
 |P_u-P_v|=M|\operatorname{Im}(w_u/w_v)|=M|\operatorname{Im}A|/B.
\]
It follows that the points are distinct and the chord is integral exactly when $B\mid M$, equivalently when all $|a_j|\le1$. This proves \eqref{eq:upper}.

\subsection*{Combining two stars in one coordinate}
More generally give coordinate $j$ a positive integer threshold $r_j$ and allow any nonnegative integer labels. Use $M=\prod_j q_j^{r_j}$. The same computation shows that distinct words give integral chords precisely when the differences are at most $r_j$ in every coordinate.

Take a maximal matching of size $h$ in $H$. Use one threshold-two coordinate for each matched pair and a threshold-one star coordinate for each unmatched vertex. In the coordinate of a matched pair give the two endpoints labels $0$ and $4$. Other vertices will receive labels in $\{1,2,3\}$, so no two of them differ by more than two.

For each two matched pairs separately, orient the four possible cross edges in a directed four-cycle, then discard those absent from $H$. Thus each endpoint receives at most one edge from the other pair. In the coordinate of a pair with labels $0,4$, assign an outside vertex label $3$ if it receives an edge from the endpoint labelled $0$, label $1$ if it receives an edge from the endpoint labelled $4$, and label $2$ otherwise. In particular unmatched vertices get label $2$ here. The only differences exceeding two arise on the matched pair itself and on the outgoing edges from its endpoints. Every edge between matched pairs is accounted for at its source. All other edges of $H$ meet an unmatched vertex or are matching edges. The words are distinct since each matched endpoint has a unique extreme label in its pair coordinate and each unmatched vertex has a unique $2$ in its own star coordinate. This proves
\begin{equation}\label{eq:matching}
 \Dc(G)\le\left(\prod_{j=1}^{h}q_j\right)^2\prod_{j=h+1}^{n-h}q_j .
\end{equation}

For triangle-free $H$ one can instead match inside a minimum vertex cover $C$. Every outside vertex, including those outside $C$, sees at most one endpoint of a given matched pair in $H$. In that pair's coordinate give all neighbours of the endpoint labelled $0$ the label $3$ and all neighbours of the endpoint labelled $4$ the label $1$, excluding the two endpoints themselves. Other outside vertices get label $2$. This accounts for both stars in full. Use single stars at the unmatched vertices of $C$ and append $\ell=\lceil\log_2 n\rceil$ binary coordinates for distinctness. Thus for a maximal matching of size $h$ in $H[C]$,
\begin{equation}\label{eq:matchingC}
 \Dc(G)\le\left(\prod_{j=1}^{h}q_j\right)^2\prod_{j=h+1}^{t-h+\ell}q_j .
\end{equation}

\section{Ptolemy and denominators}
Let $x,y$ and a finite set $W$ of other points be on one circle. Suppose the chord $L=|x-y|$ and all distances from $x,y$ to $W$ are integers. For distinct $a,b\in W$ write $d_{ab}=|a-b|$. By Ptolemy's theorem, with signs depending on cyclic order,
\begin{equation}\label{eq:den}
 Ld_{ab}=\pm d_{xa}d_{yb}\pm d_{xb}d_{ya}\in\Z.
\end{equation}
In particular all chords inside $W$ are rational with reduced denominators dividing $L$. Form the graph $F$ on $W$ with an edge for each pair at nonintegral distance.

\begin{lemma}\label{lem:prime}
If $F$ is $C_4$-free, then for the primes $p_1,p_2,\ldots$ in increasing order,
\[
 L\ge\prod_{j=1}^{\tau(F)}p_{\lceil j/2\rceil}.
\]
\end{lemma}
\begin{proof}
For a prime $p\mid L$ let $B_p$ be the graph on $W$ whose edges are those pairs for which the chord denominator is divisible by $p$. Write $w(ab)=-v_p(d_{ab})$ for the exponent of $p$ in the reduced denominator of an edge of $B_p$. Thus $w(ab)>0$.

\emph{No triangles in $B_p$.} Let $R$ be the radius of the circle. For an edge $ab$ of $B_p$ put $u_{ab}=d_{ab}/(d_{xa}d_{xb})$. Heron's formula and the circumradius formula for the triangle $xab$ give
\[
 \frac{1}{R^2u_{ab}^2}
 =-1+\frac{2(d_{xa}^2+d_{xb}^2)}{d_{ab}^2}
    -\frac{(d_{xa}^2-d_{xb}^2)^2}{d_{ab}^4}
 \equiv -1\pmod{p^2}.
\]
Here congruences use rational numbers with denominators coprime to $p$. The identity follows by dividing sixteen times the squared area by $d_{ab}^4$, and the congruence follows since $d_{xa},d_{xb}$ are integers and $1/d_{ab}$ is divisible by $p$ in this ring.

For any two edges, the square of the ratio of their $u$-values is therefore congruent to $1$ modulo $p^2$. The ratio itself has $p$-valuation zero. For odd $p$ it is $1$ or $-1$ modulo $p^2$, by factoring the difference of squares. For $p=2$ it is odd. If $abc$ were a triangle of $B_p$, Ptolemy applied to $x,a,b,c$ and division by $d_{xa}d_{xb}d_{xc}$ would yield
\[
 \pm u_{ab}\pm u_{bc}\pm u_{ca}=0.
\]
After division by $u_{ab}$ this is impossible modulo $p^2$ for odd $p$, since none of $1,-1,3,-3$ is divisible by $p^2$. It is impossible modulo two for $p=2$ as well.

\emph{Controlling disjoint edges.} If $ab,cd$ are disjoint edges of $B_p$, Ptolemy gives
\[
 d_{ab}d_{cd}=\pm d_{ac}d_{bd}\pm d_{ad}d_{bc}.
\]
At most one of the four cross pairs belongs to $B_p$. Two sharing a vertex would complete a triangle in $B_p$, and two disjoint ones would complete a four-cycle in $F$. Since the left side has valuation $-w(ab)-w(cd)$, at least one product on the right has valuation at most $-w(ab)-w(cd)$. Thus exactly one cross pair $e$ is in $B_p$, with
\[
 w(e)\ge w(ab)+w(cd).
\]
In particular $p^2\mid L$ by \eqref{eq:den}. Also, all edges of $B_p$ lie in one connected component if there are any.

A simple path with four consecutive edges $e_1,e_2,e_3,e_4$ would give both $w(e_2)\ge w(e_1)+w(e_3)$ and $w(e_3)\ge w(e_2)+w(e_4)$, a contradiction. Cycles of lengths three and four have already been excluded, and every longer cycle contains such a path. Thus the component containing edges is a tree of diameter at most three. It is a star or two stars with adjacent centres, as seen by taking the middle vertex or vertices of a longest path. Hence $\tau(B_p)\le2$, and $\tau(B_p)=2$ requires two disjoint edges and so $p^2\mid L$. Taking the union of covers gives
\[
 \tau(F)\le \sum_{p\mid L}\tau(B_p)\le \sum_{p\mid L}\min\{2,v_p(L)\},
\]
where $v_p$ denotes the usual prime exponent on nonzero rational numbers. The smallest product of $\tau(F)$ primes with each repeated at most twice uses the initial primes twice in order.
\end{proof}

\section{Finding the circle and the two anchors}
We use the following theorem of Alp\"oge, an anonymous collaborator and Claude \cite{aac}. For a finite set of more than $N=\operatorname{ack}(12,5)$ points in the plane with all pairwise distances rational, all but at most four lie on a line or on a circle. Here $\operatorname{ack}$ is Mathlib's Ackermann function. The statement \texttt{RationalDistanceSetsNearLineOrCircle.Statement} quantifies over sets in the real Euclidean plane. For a finite set, its extended cardinality is its usual cardinality. For the cliques to which we apply the theorem, all distances are integers, and the prohibition on three collinear vertices leaves only the circle alternative whenever the retained set has at least three points. Sutherland's checks \cite{mit} concern this input. The deductions below are ordinary mathematical proofs.

\begin{lemma}\label{lem:circle}
Suppose $H=\overline G$ is $C_4$-free, $t=\tau(H)$ and $t$ is sufficiently large. Every integral realization contains points $x,y,W$ as in Lemma~\ref{lem:prime} with $F=H[W]$ and $\tau(F)\ge t-O(\sqrt t)$.
\end{lemma}
\begin{proof}
We first show that one circle $S$ contains all but a bounded number of vertices. This step may be omitted for a realization on a circle. Set $m=N+15$. Since $H$ is $C_4$-free, it contains no $K_4$. Thus by Ramsey's theorem, for sufficiently large $n$ there is an independent set $A$ of size $m$ in $H$. The arithmetic input gives a circle $S$ containing at least $m-4$ of the points of $A$.

Since $H$ contains no four-cycle, at most $\binom m2$ vertices outside $A$ have two or more neighbours in $A$. Among the remaining vertices outside $A$ and off $S$ there cannot be five independent ones in $H$. Otherwise these five together with the vertices of $A\cap S$ adjacent in $H$ to none of the five form a clique of $G$ with at least $m-9$ points on $S$. The input gives a circle containing all but four points of this clique. It shares at least three points with $S$, hence equals $S$, a contradiction. By Ramsey's theorem the number of such remaining vertices is bounded in terms of $R(4,5)$ alone. This proves the claim.

To choose the anchors, observe that any two vertices of $H$ have at most one common neighbour. Thus $\sum_v\binom{d_H(v)}2\le\binom n2$. By convexity the average degree is at most $1+\sqrt n$. If $n\le2t$, at least half of the vertices have degree at most $2+2\sqrt{2t}$. For large $t$ at least four of these lie on $S$, and two are nonadjacent in $H$ since $H$ has no $K_4$. If $n>2t$, use instead the independent set $I$ outside a minimum vertex cover of $H$. Since all its neighbours lie in the cover, $\sum_{v\in I}\binom{d_H(v)}2\le\binom t2$. The average degree over $I$ is at most $1+t/\sqrt{|I|}\le1+\sqrt t$. Again we can choose two vertices $x,y$ on $S$ of degree $O(\sqrt t)$ nonadjacent in $H$.

Obtain $W$ by deleting all points outside $S$, the two anchors, and their neighbours in $H$. Every remaining point is joined to both anchors in $G$. Each of the $O(\sqrt t)$ deleted vertices decreases the vertex cover number by at most one.
\end{proof}

\section{The asymptotic estimates}
By the prime number theorem and its version in the progression $1\bmod 4$, $p_j\sim j\log j$ and $q_j\sim 2j\log j$. Stirling's formula and $\sum_{j=2}^k\log\log j=k\log\log k+o(k)$ give
\begin{align*}
 \sum_{j\le k}\log q_j&=k(\log k+\log\log k-1+\log 2+o(1)),\\
 \sum_{j\le k}\log p_{\lceil j/2\rceil}&=k(\log k+\log\log k-1-\log 2+o(1)).
\end{align*}
Replacing $k=t$ in the second sum by $t-O(\sqrt t)$ changes it by $o(t)$. This proves the lower bound of Theorem~\ref{thm:cover} by Lemmas~\ref{lem:prime} and~\ref{lem:circle}. For the upper bound \eqref{eq:upper}, the extra $\lceil\log_2 n\rceil$ possible terms in the first sum contribute $O(\log n\log(t+\log n))$. For $t\le(\log n)^2$ this is $O(\log n\log\log n)$, and otherwise it is $O(\sqrt t\log t)=o(t)$.

For the refinement of Theorem~\ref{thm:cover}, the unmatched vertices of $C$ in \eqref{eq:matchingC} are independent in $H$, so $t-2h\le n-t=o(t)$. Write $Q(k)=\sum_{j\le k}\log q_j$. The logarithm of the product in \eqref{eq:matchingC} is
\[
 Q(h)+Q(t-h+\ell)=t(\log t+\log\log t-1+o(1)),
\]
since both arguments are $(1/2+o(1))t$ and their sum is $t+O(\log t)$. Here the $\log 2$ from the prime progression cancels the $-\log 2$ from the two half-size arguments.

To obtain the uniform upper bound of Theorem~\ref{thm:main}, suppose first that $n-t\le n/\sqrt{\log n}$. The unmatched vertices of a maximal matching in $H$ are independent, so $n-2h\le n-t=o(n)$. Formula \eqref{eq:matching} gives $Q(h)+Q(n-h)=n(\log n+\log\log n-1+o(1))$ as an upper bound on $\log \Dc(G)$. Otherwise \eqref{eq:upper} saves at least $\lfloor n/(2\sqrt{\log n})\rfloor$ of the largest terms of $Q(n)$ for large $n$. Each saved term is at least $\log(n/2)$, so the saving exceeds any fixed multiple of $n$ for sufficiently large $n$.

For the lower bound of Theorem~\ref{thm:main} we construct $C_4$-free graphs $H$ with independence number $o(n/\log n)$. On $n$ labelled vertices include each edge independently with probability $p=n^{-5/6}$. The expected number of four-cycles is at most $(np)^4=n^{2/3}$. With probability tending to one there are at most $n^{11/12}$ such cycles. For $s=\lceil n^{11/12}\rceil$, the probability of an independent set of size $s$ is at most
\[
 n^s\exp(-ps(s-1)/2)=o(1),
\]
since $ps/\log n\to\infty$. Choose a graph with both properties and isolate one chosen vertex of each four-cycle by deleting all incident edges. Any independent set in the new graph becomes independent in the original one on removal of the chosen vertices. Thus its size is $O(n^{11/12})$ and the resulting $C_4$-free graph $H$ has $t=n-O(n^{11/12})$.

Applying Theorem~\ref{thm:cover} to $G=\overline H$ and combining with the uniform upper bound gives
\[
 -1-\log 2+o(1)
 \le \frac{\log D_n}{n}-\log n-\log\log n
 \le \frac{\log D_{\circ,n}}{n}-\log n-\log\log n
 \le -1+o(1).
\]
This proves Theorem~\ref{thm:main}.

The examples may be required to have three universal vertices by starting with three fewer vertices and appending three isolated vertices to $H$. In this case the infimum is attained. Below a fixed diameter bound there are finitely many integral side-length triples for the triangle of universal vertices. After fixing this triangle up to congruence, every remaining point lies on two circles of bounded integer radii about distinct fixed centres. Hence only finitely many configurations occur up to congruence below the bound.

\section{An exact constant for rational coordinates}
Let $D_n^{\mathbb Q}$ and $D_{\circ,n}^{\mathbb Q}$ denote the corresponding extrema when all vertex coordinates are required to be rational. The Gaussian construction has rational coordinates. In this setting we can close the factor of two in Theorem~\ref{thm:main}.

\begin{theorem}
As $n\to\infty$,
\[
 (D_n^{\mathbb Q})^{1/n}\sim (D_{\circ,n}^{\mathbb Q})^{1/n}\sim\frac{n\log n}{e}.
\]
The assertion on a circle holds independently of \cite{aac}.
\end{theorem}
\begin{proof}
In Lemma~\ref{lem:prime}, translate the anchor $x$ to the origin. For $p=2$ or $p\equiv 3\pmod4$, every point $(a,b)\in W$ has both coordinates with reduced denominators coprime to $p$. Indeed, if $m=\min(v_p(a),v_p(b))<0$, with $v_p(0)=+\infty$, dividing both coordinates by $p^m$ gives a pair with denominators coprime to $p$ and at least one numerator coprime to $p$. The sum of their squares is nonzero modulo $p$ for odd $p$, since $-1$ is a nonsquare. For $p=2$ this sum is nonzero modulo four. Hence $v_p(a^2+b^2)\le 2m+1<0$, contradicting integrality of the distance to $x$.

Coordinate differences also have denominators coprime to $p$, so the same holds for every squared chord and therefore for every rational chord inside $W$. Thus the primes in the product of Lemma~\ref{lem:prime} may be replaced by $q_j$, the primes congruent to $1\bmod 4$. For the same graphs as in Theorem~\ref{thm:main}, putting $k=\tau(F)=n-O(n^{11/12})$ gives
\[
 \log L\ge\sum_{j\le k}\log q_{\lceil j/2\rceil}
 =n(\log n+\log\log n-1+o(1)).
\]
This matches the upper bound. For realizations already on a circle the argument only needs the choice of two anchors in Lemma~\ref{lem:circle}.
\end{proof}

\section{Integer labels from a circular realization}\label{sec:labels}
We now give a converse to the Gaussian construction for graphs with two universal vertices, with no condition on four-cycles. It assigns a cost to each coordinate of a representation by integer labels. Write $p_j$ for the $j$th prime and $q_j$ for the $j$th prime congruent to $1$ modulo $4$.

Given an increasing sequence of primes $r=(r_j)$ and a graph $F$, define $M_r(F)$ to be the minimum of $\prod_{j=1}^k r_j^{b_j}$ over positive integer thresholds $b_j$ and integer labels $a_{vj}\in[0,2b_j]$ such that
\[
 uv\in E(F)\quad\Longleftrightarrow\quad
 |a_{uj}-a_{vj}|>b_j\ \text{for some }j.
\]
Repeated words are allowed. The empty product handles the edgeless graph, and single stars with threshold one always give a representation.

\begin{lemma}\label{lem:labels}
In the setting of \eqref{eq:den}, $M_p(F)\le L$. If the coordinates are rational, then $M_q(F)\le L$. The same bounds hold on adjoining $x,y$ as isolated vertices of $F$.
\end{lemma}
\begin{proof}
We can suppose $W$ is nonempty. All chords are rational by \eqref{eq:den}. The diameter $D$ of the ambient circle satisfies $D^2\in\mathbb Q$ by the circumradius formula and Heron's formula for any inscribed triangle. In the rational-coordinate case the triangle's area is rational and hence so is $D$.

Choose half-angles $\theta_v$ so that the directed central angle from $x$ to $v$ is $2\theta_v$, with $\theta_x=0$. By the inscribed angle theorem and the cosine rule, $\cos\theta_v$ is rational up to sign and hence rational. Also $\sin\theta_v=\pm d_{xv}/D$ for $v\ne x$. Thus
\[
 w_v=e^{i\theta_v}\in K=\mathbb Q(i/D),\qquad
 w_v\overline w_v=1,\qquad
 d_{uv}=\pm\frac{D}{2i}(w_u/w_v-w_v/w_u).
\]
Here $K$ is imaginary quadratic and $D/(2i)$ belongs to $K$.

Fix a prime $p$ and choose a valuation $\nu$ of $K$ above it normalized by $\nu(p)=1$. Put $s=\nu(D/(2i))$ and $a_v=\nu(w_v)$. When $a_u\ne a_v$,
\[
 v_p(d_{uv})=s-|a_u-a_v|,
\]
and otherwise $v_p(d_{uv})\ge s$. If $s<0$, integrality of every chord from $x$ forces all $a_v=a_x=0$. Moreover $\nu(w_v^2-1)\ge-s$ for all $v$, so $\nu(w_u^2-w_v^2)\ge-s$ and every chord is $p$-integral. When $s\ge0$ and $p$ does not split in $K$, conjugation fixes the valuation, hence all $a_v=0$ by the norm identity. Again every chord is $p$-integral.

Consequently a prime occurring in a denominator must split, and in that case $s,a_v$ are integers. If $D$ is rational, $K=\mathbb Q(i)$ and such primes are $1\bmod 4$, excluding $2$ as well. For each prime occurring in a denominator we have $s\ge0$, $|a_v|\le s$ by integrality at $x$, and the largest denominator exponent is
\[
 g=\max_v a_v-\min_v a_v-s,\qquad 1\le g\le s.
\]
The denominator divides $L$ by \eqref{eq:den}, so $g\le v_p(L)$. Subtract the minimum label. The labels now range from $0$ to $s+g$. Replace each $a$ by
\[
 \begin{cases}
 a&0\le a\le g,\\
 g&g\le a\le s,\\
 a-s+g&s\le a\le s+g .
 \end{cases}
\]
A difference exceeds $s$ before this change exactly when it exceeds $g$ afterwards. Indeed both tests can hold only across the two outer intervals, where the change subtracts $s-g$ from the difference. This gives a coordinate of threshold $g$ detecting exactly the chords with a factor $p$ in their denominator. Taking all such primes and replacing them in increasing order by the initial primes in the relevant sequence can only decrease the product, which initially divides $L$. The two anchors are isolated in this graph.
\end{proof}

For any $C_4$-free graph $F$, each coordinate above contributes at most two to the cover number, and a threshold of one contributes at most one. Indeed, the edges detected in a coordinate run between labels below and above the threshold. On each side their neighbourhoods are nested. There can be at most one vertex of degree at least two on each side, since two would give a four-cycle. If there are edges, the vertices with smallest and largest labels form a cover, since an edge avoiding both would give a four-cycle with them. For threshold one the graph of detected pairs is complete bipartite on its nonisolated vertices and hence a star. Thus
\[
 M_r(F)\ge\prod_{j=1}^{\tau(F)}r_{\lceil j/2\rceil}.
\]
This gives a second proof of Lemma~\ref{lem:prime}.

\begin{theorem}
Let $G$ be a graph on $n\ge3$ vertices with two universal vertices. Write $D_{\circ}^{\mathbb Q}(G)$ for the infimum of the diameters of its circular realizations with rational coordinates. Then
\[
 M_q(\overline G)\ \le\ D_{\circ}^{\mathbb Q}(G)\
 \le\ M_q(\overline G)\exp\bigl(O((\log n)^2)\bigr).
\]
\end{theorem}
\begin{proof}
Take the universal vertices as $x,y$ in Lemma~\ref{lem:labels}, putting all other vertices in $W$. For the upper bound take minimizing words for $\overline G$. Each coordinate must witness some pair that no other coordinate detects, since otherwise deleting it and reindexing would strictly decrease the product. Thus $k\le\binom n2$. Append $\ell=\lceil\log_2 n\rceil$ threshold-one binary coordinates to distinguish the vertices. The resulting words give a rational-coordinate circular realization by the Gaussian construction with diameter at most
\[
 M_q(\overline G)\prod_{j=k+1}^{k+\ell}q_j .
\]
The extra product has logarithm $O((\log n)^2)$ since $q_{k+\ell}=O(n^2\log n)$.
\end{proof}

\subsection*{Individual graphs without universal vertices}
We can also estimate diameters in the plane for a given graph with $C_4$-free complement. Write $D^{\mathbb Q}(G)$ for the infimum over integral realizations with rational coordinates and put $P_q(m)=\prod_{j=1}^m q_j$, with $P_q(0)=1$.

\begin{theorem}\label{thm:individual}
Suppose $H=\overline G$ is $C_4$-free with $t=\tau(H)$. Uniformly as $t\to\infty$,
\[
 \log D^{\mathbb Q}(G)=\log M_q(H)+O(\sqrt{t}\log t+\log n\log\log n).
\]
The same estimate holds for $D_{\circ}^{\mathbb Q}(G)$, independently of \cite{aac}. If $H$ also has no triangles, then
\[
 M_q(H)=\min_{C} P_q(h_C)P_q(|C|-h_C),
\]
where $C$ ranges over all vertex covers of $H$ and $h_C$ is the maximum matching size in $H[C]$.
\end{theorem}
\begin{proof}
The single-star construction gives $M_q(H)\le P_q(t)$, so an optimal representation has at most $t$ coordinates. The same is true for every induced subgraph, since the restriction of a cover still covers the induced edges. Appending binary labels for distinctness costs at most $O(\log n\log(t+\log n))$ in the logarithm, within the displayed error by the two cases of Section~5. Conversely, in any rational-coordinate realization obtain $W$ as in the proof of Lemma~\ref{lem:circle}, discarding $s=O(\sqrt t)$ vertices. By Lemma~\ref{lem:labels}, $M_q(H[W])\le L$. Put each omitted vertex at the middle label in every old coordinate, and append one star coordinate per omitted vertex to recover all missing incidences. The extra cost in the logarithm is at most $s\log q_{t+s}=O(\sqrt t\log t)$. This proves the estimate.

If $H$ has no triangles, the argument for \eqref{eq:matchingC}, without the final binary coordinates, gives the claimed upper bound for every cover $C$. For the reverse bound, in each coordinate with edges choose a cover of one vertex if possible, and otherwise choose the two adjacent extremal vertices as above. Their number is at most the threshold. The union $C$ of the chosen sets covers $H$. Assign each vertex of $C$ to one coordinate that chose it. Coordinates assigned two vertices now give disjoint edges in $H[C]$, say $h\le h_C$ in number. Ignoring all other powers apart from the assigned ones and placing the largest exponents first gives a cost at least $P_q(h)P_q(|C|-h)$. This decreases as $h$ increases up to $\lfloor |C|/2\rfloor$, giving the desired bound.
\end{proof}

\paragraph{Provenance.}
OpenAI Codex formulated the extremal version of the question, developed the arguments, searched for prior work and wrote the manuscript. An exact arithmetic check of the matching construction covered all labelled graphs on two through six vertices. No part of this contribution has been checked and understood by a human. The Lean verification cited here applies only to the arithmetic input.

\end{document}